%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}

\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{Sharp Lipschitz extension into Euclidean space of prescribed dimension}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: abstract.tex
For maps from arbitrary subsets of real $L_p$, $1\le p\le2$,
into Euclidean $n$-space, the optimal worst-case Lipschitz
extension factor has order $n^{1/p-1/2}$ with absolute
constants. This answers Problem~1 of Johnson and Lindenstrauss.

For real Banach spaces $X,W$ with $\dim W=n$, the factor is
at most $C a_n(X)a_n(W^*)$. Here $\sqrt n\,a_n$ is the
supremum of mean displacements in $n$ dyadic martingale steps of
length at most one, with a floor of $\sqrt n$.
We extend scalar pairings and control their mixed differences.
An operator version realizes every possible growth rate, up to
constants, for the extension cost of the worst $n$-dimensional
projection of a Hilbert-valued map on one fixed compact set.
For each separable subspace $X$ of $L_1$ we construct one
isometry from a countable compact subset of $\ell_1$ into $X$.
After any bounded linear map from $X$ to a Hilbert space,
its extension cost equals the worst cost over all contractions
into $X$ on subsets of all metric spaces. This cost is unchanged
if the extension on $\ell_1$ must be linear. It equals the least
norm of a linear extension to the ambient $L_1$ space and is
given by a Gaussian trace formula.

%% file: manuscript.tex
\section{How much does one direction cost?}

A real 1-Lipschitz function on a nonempty $T$ extends by
$\inf_{a\in T}(f(a)+d(x,a))$. Apply this in each Euclidean
coordinate. A unit step may change all $n$ coordinates by one,
giving loss $\sqrt n$. For a Hilbert source, Kirszbraun's
theorem gives loss one. How does the dimension enter between
these endpoints?

Let $X=L_p$ on any measure space, $1\le p\le2$, and set
$\theta=1/p-1/2$. We use real scalars. Write $|\cdot|$ for
Euclidean norm and $d$ for the distance in $X$.

\input{sections/claim}

The constant $C$ is absolute. The power is necessary even on
finite subsets of $L_p([0,1])$, as we show in
Section~\ref{sec:witness}. Johnson and
Lindenstrauss~\cite[Problem~1]{jl} asked for the upper bound
for $1<p<2$ with a constant allowed to depend on $p$. Their
proof of Theorem~3 gives the matching dependence on dimension.
Counting prescribed points
cannot suffice for the upper bound. The number of points may be
arbitrarily large even for a map into the plane.

\subsection{A test lasting exactly \texorpdfstring{$n$}{n} steps}

The same dimension has a second interpretation. In a Banach
space $E$ start at zero. At each step choose a vector of norm
at most one, using the previous signs, then add or subtract it
by a fresh fair coin. Write $a_n(E)$ for the larger of one
and the supremum of the expected final norm divided by $\sqrt n$.
For a Hilbert space $a_n=1$ by
orthogonality. For $L_p$ the scalar inequality in the proof
below gives $a_n\le n^\theta$.

For arbitrary real Banach spaces $X,W$ with $\dim W=n$,
Theorem~\ref{thm:finite} bounds the Lipschitz extension
factor from subsets of $X$ into $W$ by
\[
                       C a_n(X)a_n(W^*).
\]
The test uses no estimate on longer trees. For example, with
$n=d^2$ and $X=\ell_1^d\oplus_\infty\ell_{4/3}$ it gives
the sharp order $\sqrt d$ for a Euclidean target. Optimizing
the bound from a single martingale type exponent over every
available exponent gives at best order $d^{3/4}$.

There is no reason to expect a power law in general.
For one map into Hilbert space, ask how hard it is to
extend its worst $n$-dimensional projection. In Section~\ref{sec:profile}
we characterize the possible growth rates. Even a single
compact set in a fixed reflexive space realizes them all.

\subsection{Comparison with extension theorems}

For linear data on a subspace, K\"onig, Retherford and
Tomczak-Jaegermann~\cite{krt} obtained a dimension bound
in terms of type and cotype. Naor and Rabani~\cite[(9)--(13)]{nr}
describe the linear bound and ask for a nonlinear analogue.
Our general theorem allows arbitrary prescribed sets. It uses
dyadic martingales in Banach spaces, a different hypothesis
from the metric conditions in their Question~6.

Why does the usual Markov type argument miss (1)? When
$p<2$, flip a random coordinate per step on the uniform
$m$-cube in $\ell_p^m$. After $m$ steps the expected number
of changed bits is $m(1-(1-2/m)^m)/2$. Thus the mean squared
displacement can be of order $m^{2/p}$ at unit step cost.
This rules out Markov type two uniformly in $m$. Using
exponent $p$ on both sides instead would require metric
Markov cotype $p$ of the target, which fails even on a
line~\cite[Theorem~1.11 and Lemmas~6.1--6.2]{mn}.
The uniform extension bound in Naor~\cite[Corollary~8]{naor}
uses $L_q$ sources with $q\ge2$. Here we need to quantify
the loss on the other side of two.

\subsection{A mixed difference}

Li~\cite[Section~2]{maurey} already uses a scalar envelope on
the product of the source with the dual target, then takes
a derivative. That construction gives the sharp smoothness
times convexity estimate in the quadratic case. We need to
recover a linear functional when the available second differences
can decay more slowly than quadratically.

A scalar extension in every direction need not depend linearly
on the direction. We retain this freedom. At one distance scale
we even allow an additive error in the data. We construct a
function $H(x,y)$ close to the scalar pairing with the data
when $y$ lies in a small ball. Only at the end do we project
back to the linear functions of $y$.

The following display gives the two ways to compare a rectangle.
Here $u$ and $u'$ are unit vectors with $|u-u'|=2s$ and $\|v\|_p=1$
in the source norm.
\[
 \begin{array}{ccc}
 H(z,u/2)&\longrightarrow&H(z+tv,u/2)\\
 \downarrow&&\downarrow\\
 H(z,u'/2)&\longrightarrow&H(z+tv,u'/2)
 \end{array}
\]
We want the difference of the horizontal increments. The
diagonals have a common midpoint, so subtracting their second
differences cancels the two midpoint terms. Translating the
source costs $t^p$ and opposite rotations cost $s^2$. Thus
the difference of slopes costs at most a constant times
$t^{p-1}+s^2/t$. The length $t=s^{2/p}$ balances these terms.
Section~\ref{sec:2} explains why the same estimate then holds at every
shorter length, even as $p$ decreases to one.

\input{sections/proof}

\section{Finite tests on the source and the dual target}

We now replace both the power inequality and the rotations.
The key is to pay $O(1/n)$ for a step of length $1/\sqrt n$
on either side. The first comparison uses $n$ steps in the
source. The second uses the same number of steps in the dual
target, where $n$ is also the dimension in a volume estimate.

For a bounded linear operator $L:E\to D$ between real Banach
spaces define
\[
 a_n(L)=\max\left\{\|L\|,\frac1{\sqrt n}
       \sup_S\mathbb E\|LS_n\|\right\}.
\]
The supremum is over the dyadic martingales described in
the introduction with $S_0=0$ and step norms at most one.
For the identity on a nonzero space this is $a_n(E)$.
Finite martingale tests for operators have a long history.
For instance Wenzel~\cite[Section~3]{wenzel} studies equal
second moments of the differences. Here we bound each step
pointwise and use only a first moment at the end.

\begin{statementblock}{Theorem}{finite}{Extension after a finite-rank map}
Let $U:X\to Y$ and $B:Z\to W$ be bounded linear operators
between real Banach spaces with $\operatorname{rank}B=n\ge1$.
Suppose $T\subset X$ and $f:T\to Z$ satisfy
\[
                \|f(a)-f(b)\|\le\|U(a-b)\|\qquad(a,b\in T).
\]
Then $Bf$ extends to a map $g:X\to B(Z)$ with
\[
                \operatorname{Lip}(g)\le C a_n(U)a_n(B^*).
                                                        \tag{9}
\]
The constant is absolute.
\prooflink{finite}{Proof}
\end{statementblock}

\begin{namedproof}{Theorem}{finite}{Proof}
We may take $W=B(Z)$. Indeed each step in its dual has a
norm-preserving lift to the old dual by Hahn--Banach.
Lift the vector chosen at each node before tossing its coin.
Applying the original adjoint to the lifted tree gives the
same image, so the adjoint test does not increase.
The case $U=0$ is immediate. By scaling $U$ and $f$ together,
and $B$ separately, assume $a_n(U)=a_n(B^*)=1$.

\paragraph{Smoothing a seminorm.}
Take $L=U$ or $B^*$ and set $r=1/\sqrt n$. For $0\le j\le n$
write
\[
 V_j(z)=\sup_S\mathbb E\|L(z+r S_j)\|,\qquad
 V(z)=\frac1n\sum_{j=0}^{n-1}V_j(z).
\]
These are even convex functions, $1$-Lipschitz and between
$\|Lz\|$ and $\|Lz\|+1$ by padding the tree with zero steps.
For $\|h\|\le r$, starting with the two steps $\pm h$ gives
\[
        \frac{V_j(z+h)+V_j(z-h)}2\le V_{j+1}(z)
                    \qquad (j<n).
\]
Averaging cancels all but the two end terms. Thus the second
difference $\Delta_h^2 V(z)=V(z+h)+V(z-h)-2V(z)$ is at most
$2/n$. Convexity improves this to $2\|h\|/(nr)$ for short
steps. For longer steps put $m=\lceil\|h\|/r\rceil$ and sum
the second differences with step $h/m$ at $z+ih/m$ with
weights $m-|i|$ for $|i|<m$. This gives at most $2m^2/n$.
Consequently, with $\omega(h)=\|h\|^2+r\|h\|$,
\[
 0\le\Delta_h^2 V\lesssim\omega(h),\qquad
 0\le\Delta_h^2(V^2)(z)\lesssim(1+V(z))\omega(h).              \tag{10}
\]
For the second bound expand the squares and use the Lipschitz
estimate on each increment. Denote the two averages by $P$ on
$X$ and $Q$ on $W^*$.

\paragraph{Arbitrary depth from one finite test.}
Let $X_i$ be a dyadic martingale of any finite depth $m$
starting at $x$. Write $h_i=X_i-X_{i-1}$ and
$J=\sum_i\omega(h_i)$. Then
\[
                \mathbb E\|U(X_m-x)\|^2\lesssim1+\mathbb E J^2 .
                                                               \tag{11}
\]
Indeed $P(X_i-x)$ has conditional mean increment between
zero and $C\omega(h_i)$ by (10), since the step norm is known
before the coin toss. The centered increments are orthogonal
in $L_2$ and have absolute values at most $2\|h_i\|$.
Their sum has second moment at most $4\mathbb E J$. Add the
initial value $P(0)\le1$ and the total drift at most $CJ$.

\paragraph{A new scalar pairing.}
On a finite nonempty $A\subset X$ suppose that $F:A\to Z$
satisfies $\|F(a)-F(b)\|\le\|U(a-b)\|+1$. We seek a
$C$-Lipschitz approximation of $BF$ with error $C$ on $A$.
Use the same trees as in (3), now allowing an unrestricted
terminal variable $Y'\in W^*$ with $\mathbb E Y'=y$. Denote by
$H(x,y)$ the infimum of
\[
 \mathbb E\left[\langle BF(a),Y'\rangle+
        K\big(P(X_m-a)^2+Q(Y')^2+J^2\big)\right]              \tag{12}
\]
for a sufficiently large absolute $K$. The use of $J^2$
allows both the data and the terminal dual vectors to grow.

Write $\nu(y)=\|B^*y\|$, a norm since $B$ is onto. As before
subtract $\langle BF(b),y\rangle$ to obtain $H_b$.
For $\|x-b\|\le 4$ and $\nu(y)\le 12$ we have $|H_b|\lesssim1$.
In fact the absolute value of the remaining random pairing is at most
\[
             (5+P(X_m-a)+\|U(X_m-x)\|)Q(Y').
\]
Apply (11) and $2uv\le u^2+v^2$ to absorb its expectation
into half the penalty plus an absolute constant. The constant
tree at $a=b$ bounds the infimum above. Hence on trees within
one of the infimum
\[
                \mathbb E[P(X_m-a)^2+Q(Y')^2+J^2]\lesssim1.
                                                               \tag{13}
\]
Retaining $\|x-b\|$ gives finiteness everywhere.

\paragraph{Why the squared cost permits splitting.}
When $\|x-b\|\le 3$, $\nu(y)\le 11$ and
$\|h\|,\|k\|\le r$ in $X,W^*$ respectively, we have
\[
 |H_b(x+h,y+k)+H_b(x-h,y-k)-2H_b(x,y)|
                          \lesssim\omega(h)+\omega(k).         \tag{14}
\]
Translate the source tree by $\pm h$ and its terminal dual
vectors by $\pm k$. The pairing changes cancel. Use (10)
and (13) on the two terminal penalties. For the reverse
inequality concatenate trees at the two endpoints. On either
branch the new first step adds
$2\omega(h)J+\omega(h)^2$ to the squared cost. Its expectation
is $O(\omega(h))$ by (13) at that endpoint. Take infima.

At fixed $x$ the same splitting with $h=0$ proves midpoint
convexity in $y$ everywhere. Local boundedness gives convexity.
Also, as in (6), a tree within $\varepsilon\le1$ of optimality
at $(x,y)$ gives a linear form $\ell$ with
\[
 |H_b(x+h,y)-H_b(x,y)-\ell(h)|\lesssim\omega(h)+\varepsilon
                         \qquad(\|h\|\le r).
\]
Use supporting planes of $P^2$ at the leaves and (10) for
the upper bound. Apply it at $-h$ and use (14) for the lower.

For $x,x'\in A$, $d=\|x-x'\|\le1$, let $D(y)=H(x',y)-H(x,y)$.
We claim
\[
       |D(y+k)-D(y)|\lesssim rd
          \qquad(\nu(y)\le9,\ \|k\|\le r).                   \tag{15}
\]
Indeed set $b=x$. At any point on the segment use a rectangle
of source length $r$ in its direction and dual increment $k$.
Subtracting (14) on the diagonals bounds the mixed difference
by $Cr^2$. At each dual endpoint the preceding affine estimate
compares every shorter positive difference quotient with that
at $r$ to within $Cr$, since $\omega(h)/\|h\|\le2r$.
Let $\varepsilon$ decrease to zero for each fixed comparison
and subdivide the segment. This proves (15).

\paragraph{A density in place of the sphere.}
We need a probability density $\rho$ on $W^*$ supported in
$\nu\le9$ with
\[
              \int|\partial_e\rho|\lesssim1/r
                           \qquad(\|e\|_{W^*}=1).            \tag{16}
\]
Use any Lebesgue measure and first normalize $\exp(-nQ)$.
For a random point $y$ with this density put
$D_e=n(Q(y+re)-Q(y))$. Translation gives $\mathbb E e^{-D_e}=1$,
so $\mathbb E(D_e)_-\le1$. By evenness and the short-step
bound $\Delta_{re}^2 Q\le2/n$, we have $\mathbb E D_e\le1$.
Convexity on parallel lines and symmetry give
$n\mathbb E|\partial_e Q|\le2\mathbb E(D_e)_+/r\le4/r$.

At least half the mass lies in $\nu\le8$. Indeed, dividing
volumes by that of the $\nu$-unit ball, the unnormalized
integral there is at least $e^{-2n}$ from the unit ball alone.
The tail outside radius eight is at most
$n\int_8^\infty t^{n-1}e^{-nt}\,dt\le2e^{-4n}$.
Multiply by a cutoff decreasing linearly from one to zero
between radii eight and nine and renormalize. Since
$\nu(e)\le1$, the product rule gives (16).

\paragraph{Recovering the data.}
Define $G(x)\in W$ by
\[
           \langle G(x),e\rangle=-\int H(x,y)\partial_e\rho(y)\,dy .
\]
The right side is linear in $e$ by integration by parts
against smooth test functions followed by uniform approximation
of $H(x,\cdot)$ on the support. All integrations by parts
also hold on lines since the functions are locally Lipschitz.
For $x\in A$, $H_x(x,\cdot)$ is bounded on $\nu\le12$ and
convex. Its slopes on $\nu\le9$ in every unit direction are
absolutely bounded. Integration by parts thus gives
$\|G(x)-BF(x)\|\lesssim1$.

For the Lipschitz estimate use (15). Average $D(y+se)$
over $0\le s\le r$, calling the result $\bar D(y)$. On the
support of $\rho$ we have $|D-\bar D|\lesssim rd$ and
$|\partial_e\bar D|=|D(y+re)-D(y)|/r\lesssim d$.
Hence
\[
  |\langle G(x')-G(x),e\rangle|
  \le\int|D-\bar D|\,|\partial_e\rho|+\int|\partial_e\bar D|\rho
  \lesssim d .
\]
For $d>1$ use the approximation error and $\|U\|,\|B\|\le1$.

Finally apply this construction on each height band as in
the proof of (1). Choosing the same nearest sites there gives
$\|F(x)-F(x')\|\le\|U(x-x')\|+8w$. Divide points and values
by $8w$ before applying the approximation. Scaling back gives
error $O(w)$ and bounded slope. Interpolation in the original
height and compactness in $W$ finish the proof.
\end{namedproof}

\subsection*{What is lost by using one exponent?}

If $X$ has dyadic martingale type $p$ with constant $M$, so
$\mathbb E\|S_m\|^p\le M^p\sum_i\mathbb E\|S_i-S_{i-1}\|^p$
at all depths starting from zero, then
$a_n(X)\le M n^{1/p-1/2}$ by Jensen. In particular (9)
recovers (1) and extends it to these sources. If $W$ has
dyadic martingale cotype $q\ge2$ with constant $N$, meaning
$\sum_i\mathbb E\|D_i-D_{i-1}\|^q\le N^q\mathbb E\|D_n\|^q$,
then $a_n(W^*)\le N n^{1/2-1/q}$ for $N\ge1$.
Indeed pair a dual martingale sum with a terminal vector of
norm at most one chosen pointwise to attain its norm.
In each pairing replace the terminal vector by the corresponding
difference of its conditional expectations. Sum and apply
H\"older and the cotype inequality. This gives extension
loss at most $CMN n^{1/p-1/q}$.

Take $X=\ell_1^d\oplus_\infty\ell_{4/3}$ and $n=d^2$.
For the first component the Euclidean second moment gives
expected final first norm at most $\sqrt{dn}$.
For the second the $4/3$-power argument gives at most
$n^{3/4}$. Thus $a_n(X)\le2\sqrt d$. The lower bound below
on the second summand shows that the resulting order
$\sqrt d$ for Euclidean targets is sharp.
In contrast, independent signs on distinct coordinates of
the second summand require $p\le4/3$ in any all-depth type
bound. On the first summand they require $M\ge d^{1-1/p}$.
Hence $M n^{1/p-1/2}\ge d^{1/p}\ge d^{3/4}$.
This is attained up to constants at $p=4/3$ by using
$\|z\|_1\le d^{1/4}\|z\|_{4/3}$ in the first summand.

\section{Why the exponent is necessary}
\label{sec:witness}

We give a finite witness to exhibit the uniformity in $p$.
There is an $m$ by $n$ sign matrix $R$, $m\asymp n$, satisfying
\[
 c|z|\le m^{-1}\|Rz\|_1\le m^{-1/2}|Rz|\le C|z|.
\]
Indeed for a random row and a fixed unit vector its inner product
$U$ has second moment one and fourth moment at most three.
Thus $\Pr(|U|\ge1/2)\ge3/16$. Also
$\mathbb E e^{tU}\le e^{t^2/2}$ by multiplying hyperbolic cosines,
so $\mathbb E e^{U^2/8}$ is absolutely bounded. Independent
rows give both outer estimates with failure probability
$O(e^{-cm})$ at that vector, by exponential Markov bounds.
Take a fixed small $\eta$-net of size at most $(1+2/\eta)^n$
by volume comparison. A sufficiently large ratio $m/n$ gives
the estimates throughout the net. The upper bound extends
at cost $(1-\eta)^{-1}$, after which the lower estimate loses
at most $C\eta/(1-\eta)$.

Put $A=m^{-1/p}R$. Norm comparison gives
$c|z|\le\|Az\|_p\le C|z|$. Prescribe $Az\mapsto z$ on a finite
$1/(100C n^\theta)$-net of the Euclidean unit sphere. By packing,
at most $(1+200C n^\theta)^n$ prescribed points suffice. Thus
the logarithm of the number of sites need only be of order
$n(1+\theta\log n)$ even when $p$ varies with $n$. Suppose
the extension has constant $B\le n^\theta$, since larger values
suffice. Smooth it by convolution on $\ell_p^m$ within radius
$1/(100\sqrt n)$, calling the resulting map $G$. Its Lipschitz
constant is at most $B$. On the sphere
$|G(Az)-z|\le 1/2$ by comparison with a net point, taking
$C\ge1$. Integrating the divergence of $G(Az)$ over the unit
ball and dividing by its volume gives
\[
 \tfrac n2\le \mathop{\rm avg}_{|z|\le1}
       \operatorname{tr}(DG(Az)A)
 \le m^{-1/p}\sum_{j=1}^m \sqrt n\, B .
\]
The first inequality uses the outward normal $z$ on the sphere
and the surface-to-volume ratio $n$. The second pairs each row
of $R$ with $DG(Az)e_j$. Hence $B\gtrsim n^{1/p-1/2}$.
Normalized indicators on disjoint intervals realize $\ell_p^m$
inside $L_p([0,1])$, so restriction gives the desired lower bound.

\section{All growth rates on one compact set}
\label{sec:profile}

Let $f:T\to H$ be Lipschitz, where $T$ is a subset of a
metric space $X$ and $H$ is an infinite-dimensional Hilbert space.
For an orthogonal projection $P$ let $e(Pf)$ be the infimum
of the Lipschitz constants of extensions to $X$ with values in
$P H$. Define
\[
               p_f(n)=\sup_{\operatorname{rank} P=n}e(Pf).
\]
Thus $p_f(1)=\operatorname{Lip}(f)$ by real-valued extension.
Boundedness of $p_f$ is equivalent to extendibility into $H$.
Indeed each finite set of data, after translation, lies in a
finite-dimensional subspace. Use weak compactness of closed
balls in the product argument of Section~\ref{sec:3}.

\begin{statementblock}{Theorem}{profiles}{Growth under projection}
For every such $f$ the sequence $p_f(n)$ is nondecreasing and
$p_f(n)/\sqrt n$ is nonincreasing.

Conversely there exist a separable reflexive space $X$,
a separable Hilbert space $H$, a compact $T\subset X$ and a
$1$-Lipschitz $f:T\to H$ with the following property.
For every nonnegative sequence $\phi$ with these two
monotonicities there are diagonal operators $U:X\to X$ and
$D:H\to H$ satisfying
\[
 \|Df(x)-Df(y)\|\le\|U(x-y)\|\quad(x,y\in T),\qquad
                         p_{Df}(n)\asymp\phi(n).
\]
In fact $p_g(n)\lesssim\phi(n)$ for every $H$-valued map $g$
on any subset of $X$ satisfying the same difference bound.
All constants are absolute. Both operators can be taken compact
when $\phi(n)=o(\sqrt n)$.
\prooflink{profiles}{Proof}
\end{statementblock}

\begin{namedproof}{Theorem}{profiles}{Proof}
Enlarging a plane and projecting back gives monotonicity.
For the other inequality fix an orthonormal basis of an
$n$-plane $P H$. Let $R$ project onto a uniform $m$-element
subset of this basis, $m\le n$. Choose extensions $G_R$ of
$Rf$ into $R H$ with constant at most $p_f(m)+\varepsilon$.
Then $(n/m)\mathbb E G_R$ extends $Pf$. Testing increments
against a unit vector $v\in P H$ costs at most
\[
 \frac nm (p_f(m)+\varepsilon)d(x,y)\,\mathbb E\|Rv\|
 \le \sqrt{n/m}\,(p_f(m)+\varepsilon)d(x,y),
\]
since $\mathbb E\|Rv\|^2=m/n$. Let $\varepsilon$ tend to zero.

\paragraph{A common upper bound.}
Choose an absolute integer $b$ large enough for the sign
matrices of Section~\ref{sec:witness} with $bk$ rows and $k$ columns.
For $k=1,2,4,\ldots$ use the spaces
\[
       X=\Big(\bigoplus_k\ell_1^{bk}\Big)_{\ell_2},
       \qquad H=\Big(\bigoplus_k\ell_2^k\Big)_{\ell_2}.
\]
The first is reflexive by duality of $\ell_2$ sums.
Let both operators multiply block $k$ by
$\lambda_k=\phi(k)/\sqrt k$. These numbers are bounded and
when they tend to zero, finite truncations converge in norm.
For the $k$-th block of a dyadic martingale starting at zero
with increments $h_i$, we have
\[
 \mathbb E\|S_n^{(k)}\|_1^2
 \le\min(n,bk)\sum_i\mathbb E\|h_i^{(k)}\|_1^2.
\]
Cauchy--Schwarz in time gives $n$. Euclidean orthogonality
followed by norm comparison gives $bk$.
Now $\lambda_k^2\min(n,bk)\le b\phi(n)^2$, using monotonicity
of $\phi$ for $k\le n$ and of $\phi(k)/\sqrt k$ otherwise.
Sum over the blocks with weights $\lambda_k^2$ and impose
unit step bounds to get $a_n(U)\le\sqrt b\,\phi(n)$.
For every rank-$n$ orthogonal projection, $a_n(P^*)=1$.
Apply (9) to $U$ and $P$. This argument permits arbitrary
interactions among blocks in the prescribed data.

\paragraph{One witness.}
In each block take the finite example of Section~\ref{sec:witness} for $p=1$
with target $\ell_2^k$. Normalize its Lipschitz constant to
one. Every extension to the block still costs at least
$c\sqrt k$. Translate a prescribed site and its value to zero.
Rescale points and values together to place the sites within
distance $1/k$ of zero. Their union $T$ is compact, and
the block maps give a single map $f$ into $H$.
Orthogonality across blocks proves both the Lipschitz bound
and the difference bound for $Df$.

For $k\le n<2k$ project onto an $n$-plane containing target
block $k$. Restrict any extension to source block $k$ and
project back to target block $k$. This forces cost at least
$c\lambda_k\sqrt k=c\phi(k)\ge c\phi(n)/\sqrt2$.
\end{namedproof}

The compactness condition is sharp. If a compact linear $U$
controls the data as above, take a finite $\delta$-net of its
unit ball image and a norming functional at each net point.
For these $N$ unit functionals $\ell_j$,
\[
 \|Ux\|\le\max_j|\ell_j(Ux)|+2\delta\|x\|.
\]
For unit steps, scalar orthogonality bounds the expected
maximum at $S_n$ by $\sqrt{Nn}\|U\|$. Since $\|S_n\|\le n$,
first letting $n$ grow and then $\delta$ decrease gives
$a_n(U)=o(\sqrt n)$. By (9) so is $p_g(n)$.
For example, $\phi(n)=\sqrt n/(2+\log n)$ yields compact
operators and data with no Lipschitz extension into $H$.

\section{One compact set tests every Hilbert-valued operator}
\label{sec:exact}

A projection forgets all singular values except zero and one.
Can one set of data detect the exact price of an arbitrary
change of scale in each direction?

Let $X$ be a separable real subspace of an $L_1$ space,
$K$ a real Hilbert space and $B:X\to K$ bounded linear.
Let $\mathcal E(B)$ be the least $L$ such that for every
metric space $M$, subset $A$ and contraction $u:A\to X$,
the map $Bu$ extends to $M$ with Lipschitz constant at most
$L$. Allow infinity. Write $c=\mathbb E|g_1|=\sqrt{2/\pi}$
for a standard normal variable.

\begin{statementblock}{Theorem}{exact}{One isometry tests every operator}
For each nonzero $X$ as above there are a countable compact
$T\subset\ell_1$ with a single accumulation point and an
isometry $f:T\to X$ such that for every $K$ and $B$,
\[
 \inf_{F:\ell_1\to K,\ F|_T=Bf}\operatorname{Lip}(F)
 =\mathcal E(B)
 =\sup_{Y,C}\frac{c\,\operatorname{tr}(P_Y B C)}
                      {\mathbb E\|Cg\|_X}.
\]
Here $Y$ runs over finite-dimensional subspaces of $K$,
$P_Y$ denotes orthogonal projection, $g$ is standard Gaussian
in $Y$ and $0\ne C:Y\to X$ is linear. An empty supremum is zero.

The value is unchanged if $F$ must be linear. It also equals
the least norm of a linear extension of $B$ to any given
$L_1$ space containing $X$ isometrically as a linear subspace.
When finite, both linear minima are attained.

Given any nondecreasing $h(t)\to\infty$, we may require a cover
of $T$ by at most $h(1/r)$ balls of radius $r$ for all sufficiently
small $r>0$.
\prooflink{exact}{Proof}
\end{statementblock}

Take $X=H=\ell_2$, using the linear isometry
$x\mapsto\sum_i x_i\gamma_i/c$ into Gaussian $L_1$, where
the $\gamma_i$ are independent standard normals.
In the supremum we may truncate $C$ to the first $d$ coordinates
and pass to the limit. Writing $B_d$ for the corresponding
restriction of $B$, the ratio becomes
$c\operatorname{tr}(C^*B_d)/\mathbb E|Cg|$ with the letter
$C$ now denoting the adjoint map from $\mathbb R^d$ to $K$
and $g$ standard in $\mathbb R^d$. Indeed the two Gaussian
norms agree in law by singular values, and every such adjoint
has finite-dimensional range.

In particular
$c\|B\|_{\mathrm{HS}}\le\mathcal E(B)\le\|B\|_{\mathrm{HS}}$,
including infinite values. Take $C=B_d$ for the lower estimate.
For the upper one, scalar extensions along the left singular
vectors cost at most the respective singular values. For the
identity in dimension $n$ the answer is $cn/\mathbb E|g|$
in that dimension, the classical Euclidean projection
constant~\cite{rutovitz}. Indeed in the finite dimensional
formula one can average $C$ of positive trace over simultaneous
signed permutations, preserving trace and decreasing the denominator.
For the identity, equality between the extension and projection
constants is classical~\cite[Theorem~1.5]{rieffel}.

More generally, the finite-dimensional formula is the usual
trace duality for factorization through $L_\infty$~\cite[(53)]{trace}.
Indeed for $C:Y\to X$ its absolutely summing norm equals
$c^{-1}\mathbb E\|Cg\|_X$. Write $Cy=\langle w,y\rangle$
pointwise with $w$ an integrable $Y$-valued function. Then
\[
 \sum_i\|Cy_i\|_X
 \le \int |w|\ \sup_{|u|\le1}\sum_i|\langle u,y_i\rangle|,
 \qquad \int |w|=c^{-1}\mathbb E\|Cg\|_X .
\]
For equality approximate $g$ by simple vectors in first mean
and take their values times their probabilities as the $y_i$.
The issue here is attaining every norm on the same sparse
isometry. The proof needs no factorization theorem.

\begin{namedproof}{Theorem}{exact}{Proof}
\textit{Extending arbitrary data.}
Let $L$ be the supremum and assume it finite. First take
a finite-dimensional $E\subset X$ and $Y=B(E)$. Let $D$
be any finite-dimensional subspace of the ambient $L_1$
containing $E$. For a standard Gaussian $g$ on $Y$ consider
the convex set of maps on $E$
\[
        c^{-1}\mathbb E[g\otimes (a(g)|_E)],
       \qquad a:Y\to D^*\ \text{measurable},\quad
              \|a(g)\|\le L .
\]
It is compact by weak compactness of the closed convex set of
these functions in Gaussian $L_2$. Its support in the trace
pairing with $C:Y\to E$ is $L\mathbb E\|Cg\|_X/c$. For the
lower estimate maximize over increasing finite subsets dense
in the dual ball of $D$. Separation therefore puts $B|_E$ in
the set. Keeping $a(g)$ on all of $D$ extends $B|_E$ linearly
with norm at most $L$, since $\mathbb E|\langle g,y\rangle|=c|y|$.
Impose linearity and agreement with $B$ on the product of weakly
compact balls of radii $L\|x\|_1$ indexed by $x$ in the ambient
space. Every finite list of these closed constraints is realized
on its span by the preceding construction, taking $E=D\cap X$.
This gives a linear extension on the whole space.

For nonempty $A$ and input data in $E$, extend $a(g)u$ by the
scalar infimum formula with constant $L$, obtaining $v_g$.
At a fixed point the infimum is upper semicontinuous in the
coefficient, hence measurable after composition with $a$.
It is bounded by comparison with one point of $A$. Then
$c^{-1}\mathbb E[g v_g]$ extends $Bu$ with constant $L$ by
pairing with unit vectors. For general data every finite
subset lies in such an $E$. Include one fixed prescribed
point and use compactness of the product of weakly compact
target balls as in Section~\ref{sec:3}.

\textit{Encoding the tests.}
Choose increasing finite-dimensional subspaces $E_j$ of $X$
with dense union, containing a common unit vector.
Take a finite $1/j$-net $N_j$ of the radius-$j$ ball in $E_j$,
including zero and that vector. Put
$S=\bigcup_j t_j N_j\subset X$. Choose $r_j=jt_j>0$ decreasing
strictly to zero so that
\[
   r_j|N_j|\le 2^{-j},\qquad
   h(1/r_j)\ge 1+\sum_{i\le j}|N_i|.
\]
For $r_{j+1}<r\le r_j$ a single ball covers the tail,
which proves the covering assertion for $S$.

Fix a linear isometry $J:X\to L_1$. We may restrict the measure
to the $\sigma$-finite union of supports of a countable dense
subset of $JX$. There is a contraction
$P:L_1\to\ell_1$ isometric on $JS$. Indeed send a function $v$ to
$\mathbf1_{\{a<v(\omega)\}}-\mathbf1_{\{a<0\}}$
on the product with the real line with Lebesgue measure.
This preserves distances in $L_1$. Almost everywhere only
finitely many of the images of $JS$ are nonzero, since
$\sum_{x\in S}\|x\|_X<\infty$. Partition by their joint values.
There are countably many patterns. Integrating over each cell
gives an $\ell_1$ contraction preserving distances on $JS$
since each difference is constant on each cell.
Take $T=PJS$ and $f(PJx)=x$ on $S$.

There is also a linear contraction $Q:\ell_1\to L_1$ with
$QPJx=Jx$ on $S$. For each nonzero pattern send its basis
vector to the integral in $a$ of the cell indicator divided
by the cell measure. This measure is positive and finite
after discarding null cells, since the pattern has a nonzero
coordinate. Send the zero pattern to zero. Cell averaging
recovers each threshold function before integration in $a$.
Thus any linear extension of $B$ to the ambient space gives,
by composition with $Q$, a linear extension of $Bf$ at no
greater cost.

\textit{Reading the trace.}
Suppose $F$ extends $Bf$ with constant $R<\infty$. Fix $Y,C$.
On $L_1$ let $U_j(v)=P_Y F(P(t_j v))/t_j$. This is
$R$-Lipschitz, vanishes at zero and satisfies
$U_j(Jx)=P_Y Bx$ on $N_j$. Hence $U_j(Jx)\to P_Y Bx$
for every $x\in X$ by density and the uniform Lipschitz bound.

Write $JCy=\langle w,y\rangle$ as above. Approximate $w$
in first mean within $1/j$ by a simple function $w_j$
with finitely many nonzero values on cells of finite measure.
Put $A_jy=\langle w_j,y\rangle$. On the span of the corresponding
cell indicators smooth $U_j$ by convolution within radius $1/j$,
getting $V_j$ with the same Lipschitz bound. Pair its derivative
on each indicator with the corresponding cell value of $w_j$.
That derivative has norm at most $R$ times the cell measure.
Thus Gaussian integration by parts gives
\[
 \mathbb E\langle V_j(A_j g),g\rangle
 =\mathbb E\operatorname{tr}(DV_j(A_j g)A_j)
 \le R\int |w_j| .
\]
The left integrand differs from $\langle U_j(JCg),g\rangle$
by at most $R(1+|g|)|g|/j$. Dominated convergence gives
$\operatorname{tr}(P_Y B C)\le (R/c)\mathbb E\|Cg\|_X$.
This proves the reverse bound for the same $T,f$.
\end{namedproof}

\subsection*{Which directions should we keep?}

Return to $X=H=\ell_2$ and its sparse set.
For any bounded $B$ with infinite-dimensional
target let $s_i$ be the limit of the $i$th singular value of
$B_d$, padding by zeros. The limit exists by the minimax principle
since $B_dB_d^*$ increases. Write $D_n$ for the diagonal operator
on $H$ with entries $s_1,\ldots,s_n$ and zeros thereafter. Then
\[
         p_{Bf}(n)=\mathcal E(D_n),\qquad
         c\Big(\sum_{i\le n}s_i^2\Big)^{1/2}
         \le p_{Bf}(n)\le\Big(\sum_{i\le n}s_i^2\Big)^{1/2}.
\]

Indeed composing on either side by contractions cannot
increase $\mathcal E$, directly from its definition.
For every rank-$n$ projection $P$, each singular value of
$PB_d$ is bounded by the corresponding entry of $D_n$.
Thus $PB_d$ factors through $D_n$ by contractions. Take the
supremum over $d$ in the trace formula and use the isometry
theorem for $PB$. Conversely choose $P$ to keep the leading
$n$ left singular directions of $B_d$, completing the plane
if necessary. The cost is at least that of the truncated
diagonal of $B_d$ by restriction of the input. These costs
converge to $\mathcal E(D_n)$ by subadditivity and the
Hilbert--Schmidt upper bound on the difference.

Consequently the very same $T,f$ realize every rate $\phi$
of Theorem~\ref{thm:profiles} up to absolute constants.
Set $a_j=\phi(j)^2$, $a_0=0$, and let $F(t)$ be the supremum
of $\mathbb E a_J$ over finitely supported nonnegative
integer variables of mean $t$. Mixing laws proves concavity.
For $n\ge1$, $a_j\le a_n\max(1,j/n)$, so
$a_n\le F(n)\le2a_n$. Since $F$ is nonnegative on the whole
half-line its slopes are nonnegative. Take $B$ diagonal with
entries $\sqrt{F(i)-F(i-1)}$. The first $n$ coordinates
attain the supremum simultaneously for every $n$, and $B$
is compact if $\phi(n)=o(\sqrt n)$. The earlier construction gives an additional guarantee.
On a reflexive ambient space it controls every map satisfying
the source bound.

\section*{Contributions and review}
The author directed the research. OpenAI coding agents developed
the arguments, compared them with earlier results and wrote
the exposition. Separate AI readings examined the original
Euclidean argument, the finite-step operator theorem,
the projection result and the sparse Hilbert isometry.
The general subspace test is a later addition.
The paper has not received external peer review or formal verification.

%% file: sections/claim.tex
\begin{statementblock}{Theorem}{dimension}{Extension into Euclidean space}

For every \(T\subset X\) and every 1-Lipschitz \(f:T\to\mathbb R^n\), \(n\ge1\), there exists \(g:X\to\mathbb R^n\) agreeing with \(f\) on \(T\) and satisfying

\[                    \operatorname{Lip}(g)\le C n^\theta .       \tag{1}\]

\prooflink{dimension}{Proof}\end{statementblock}

%% file: sections/proof.tex
\section{Two ways to move a martingale}\label{sec:1}

Let \(A\) be a nonempty finite subset of \(X\). Suppose \(F:A\to\mathbb R^n\) satisfies

\[                 |F(a)-F(b)|\le d(a,b)+1 .                    \tag{2}\]

The additive error permits jumps. We will recover a Lipschitz map within a constant of \(F\) everywhere on \(A\).

For \(x\in X\) and \(|y|\le1\), consider a finite binary probability tree with equally likely children. On it take an \(X\)-valued martingale \(X_i\) with \(X_0=x\), a terminal variable \(Y\) in the Euclidean unit ball with \(\mathbb E Y=y\), and a terminal choice \(a\in A\). All may be dependent. The depth \(m\) is arbitrary and can be zero. Define \(H(x,y)\) as the infimum of

\[ \mathbb E\left[
    \langle F(a),Y\rangle+8\|X_m-a\|_p^p+
                 32\sum_{i=1}^m\|X_i-X_{i-1}\|_p^p
           \right].                                          \tag{3}\]

Only the mean of the terminal dual vector is prescribed.

\subsection{Local bounds}\label{local-bounds}

For \(b\in A\), subtract \(\langle F(b),y\rangle\) from \(H\) and write the result as \(H_b\). If \(d(x,b)\le3\), then \(|H_b(x,y)|\lesssim1\) on the whole ball. Moreover every tree within one of the infimum satisfies

\[ \mathbb E\left[ |F(a)-F(b)|+\|X_m-a\|_p^p+
           \sum_{i=1}^m\|X_i-X_{i-1}\|_p^p \right]\lesssim1 .   \tag{4}\]

Indeed the constant tree with \(a=b\) gives the upper bound. For the other direction use \(|F(a)-F(b)|\le 4+\|X_m-a\|_p+\|X_m-x\|_p\). The last term has \(p\)-th moment at most the expected sum of the step powers. At each split this follows by integrating the scalar inequality \((|u+v|^p+|u-v|^p)/2\le |u|^p+|v|^p\), itself a consequence of Jensen applied to the squares and subadditivity of the power \(p/2\). Now use \(t\le1+t^p\). This also proves finiteness everywhere by retaining \(d(x,b)\) in the bound.

Starting with the two children \(x+h,x-h\) and continuing with any two trees, padding the shorter by constant steps, gives

\[ H_b(x+h,y+k)+H_b(x-h,y-k)-2H_b(x,y)\ge-64\|h\|_p^p .          \tag{5}\]

Here both dual endpoints must belong to the ball. At \(h=0\) this gives midpoint convexity in \(y\). Boundedness gives convexity in the interior, and \(H_b(x,\cdot)\) is absolutely Lipschitz on the ball of radius \(3/4\) by the secant inequalities.

\subsection{Translate the source}\label{translate-the-source}

A tree within \(\varepsilon\le1\) of the infimum gives a continuous linear form \(\ell\) on \(X\) such that

\[ |H_b(x+h,y)-H_b(x,y)-\ell(h)|
                          \le C\|h\|_p^p+\varepsilon .         \tag{6}\]

Translate the whole source tree by \(h\). Only the terminal distance changes in (3). Take the linear term of its \(p\)-th power at \(X_m-a\), including the coefficient eight, and average. At \(p=1\) use a supporting functional. The remainder is nonnegative by convexity and at most twice the step power before multiplication by eight, by the scalar inequality above applied to both signs. This gives the upper estimate. Apply it at \(-h\) and use (5) for the lower. In particular for \(d(x,b)\le2\) the norm of \(\ell\) is bounded by testing unit steps in the local bounds. There is no geometric series whose constant deteriorates as \(p\) tends to one.

\subsection{Rotate the terminal vectors}\label{rotate-the-terminal-vectors}

Let \(u,u'\) be two unit vectors with \(|u-u'|=2s\), \(s\le1/2\). Set \(y_+=u/2\), \(y_-=u'/2\) and \(y_0=(y_++y_-)/2\). For \(d(x,b)\le2\) we have

\[ \left|H_b(x+h,y_+)+H_b(x-h,y_-)-2H_b(x,y_0)\right|
                 \lesssim \|h\|_p^p+s^2 .                    \tag{7}\]

The lower bound is (5). For the upper bound start at \(y_* = y_0/(2|y_0|)\) on the sphere of radius \(1/2\). The two rotations in the plane of the vectors sending \(y_*\) to \(y_\pm\) through opposite angles, and fixing the orthogonal complement, satisfy \(\|R_++R_--2I\|\le 2(1-\sqrt{1-s^2})\le2s^2\). Use the identity when \(s=0\). Take one near minimizing tree at \((x,y_*)\). Translate its source by \(\pm h\) and rotate each terminal \(Y\) by \(R_\pm\). These are admissible trees. The terminal distance terms cost \(O(\|h\|_p^p)\) in the sum of the two changes, while the pairing terms cost at most \(2s^2\mathbb E|F(a)-F(b)|\) after subtraction of the linear function. Use (4). Replacing \(y_*\) by \(y_0\) in the center costs \(O(s^2)\) by the interior Lipschitz estimate. Let the error in the infimum tend to zero. This proves (7).

\section{Recover a vector by reflection}\label{sec:2}

\begin{statementblock}{Lemma}{coarse}{Removal of an additive error}

Under (2) there is \(G:A\to\mathbb R^n\) with \(|G-F|\le C\) and \(\operatorname{Lip}(G)\le C n^\theta\).

\end{statementblock}

\begin{namedproof}{Lemma}{coarse}{Proof}

For \(u\) uniform on the unit sphere put

\[                  G(x)=2n\,\mathbb E_u H(x,u/2)u .\]

Only the values on \(A\) are required. Fix a unit test vector \(e\), let \(u'\) be the reflection of \(u\) across \(e^\perp\), and set \(s=|\langle u,e\rangle|\). Pairing with \(e\) gives

\[  \langle G(x),e\rangle
      = n\,\mathbb E_u\big[(H(x,u/2)-H(x,u'/2))\langle u,e\rangle\big].\]

For \(x\in A\) the contribution of the linear function \(\langle F(x),y\rangle\) is exactly \(\langle F(x),e\rangle\) since \(n\mathbb E s^2=1\). The remainder is bounded by \(Cn\mathbb E s^2\) by the interior Lipschitz estimate. This proves the error bound.

Suppose \(x,x'\in A\) with \(d(x,x')\le1\) and take \(b=x\). Along the segment from \(x\) to \(x'\) we claim that the difference \(H_b(\cdot,y_+)-H_b(\cdot,y_-)\) has slope at most

\[                         C s^{2-2/p}.                          \tag{8}\]

The case \(s=0\) is immediate. For \(s>1/2\) the bounded slopes from (6) suffice, including in dimension one. Otherwise use the comparison length \(t=s^{2/p}\). At any point \(z\) on the segment and any unit vector \(v\) take the rectangle with source endpoints \(z,z+tv\) and dual endpoints \(y_+,y_-\). Subtract (7) for its two diagonals with common center. The absolute value of the mixed difference is at most \(C(t^p+s^2)\).

For each of the two dual values, the difference quotient at \(z\) along \(v\) at any length \(0<a\le t\) differs from the quotient at \(t\) by at most \(Ct^{p-1}\) by (6). Use the same tree at both lengths, then let its error decrease to zero for these fixed lengths. Therefore the difference of the two quotients at \(a\) is at most \(C(t^{p-1}+s^2/t)=C s^{2-2/p}\). Subdivide the segment into steps of length at most \(t\) to prove (8).

Consequently the Lipschitz cost in direction \(e\) is at most

\[        Cn\mathbb E s^{3-2/p}\le Cn(\mathbb E s^2)^{(3-2/p)/2}
                                   = C n^\theta .\]

The error estimate and (2) give an absolute slope for distances above one. This proves the lemma.\end{namedproof}

By rescaling, data of oscillation at most \(B(d+\delta)\) admit error \(CB\delta\) and slope \(CBn^\theta\) for every \(B,\delta>0\).

\section{From coarse data to exact extension}\label{sec:3}

\begin{namedproof}{Theorem}{dimension}{Proof}

The empty prescribed set is trivial. Extend continuously to its closure at height zero. For \(\delta(x)=d(x,T)>0\) choose \(a_x\in T\) at distance at most \(2\delta(x)\) and set \(F(x)=f(a_x)\). Work on an arbitrary finite sample. For dyadic \(w\) take the band \(w/2\le\delta(x)\le2w\). There \(|F(x)-F(y)|\le d(x,y)+8w\). The lemma gives maps on the bands with error \(Cw\) and slope \(C n^\theta\).

More generally, suppose we have maps into a normed space with error \(CKw\) and slope \(CK\) for \(K\ge1\), with the same band bound for \(F\). Between heights \(w\) and \(2w\) interpolate the two corresponding maps linearly in height. The error is \(O(K\delta)\). If \(d(x,y)\) is below a quarter of the greater height, all active radii are comparable to that height. Common weight uses the band slopes. The remaining mass at either point is at most \(C d(x,y)/\max(\delta(x),\delta(y))\) by the piecewise linear weights. It costs at most \(CK\max(\delta(x),\delta(y))\) per unit by comparison to \(F(x)\). Otherwise use the error estimates and \(d(a_x,a_y)\le d(x,y)+2\delta(x)+2\delta(y)\) directly, also covering prescribed points.

This proves (1) on finite samples. Include a fixed prescribed point translated to value zero. In the product of compact target balls of radii \(CK\) times the distances to that point, the agreement and slope constraints are closed. Every finite family holds simultaneously, proving the assertion by compactness.\end{namedproof}

%% file: main.bbl
\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{DGM{\etalchar{+}}22}

\bibitem[DGM{\etalchar{+}}22]{trace}
A.~Defant, D.~Galicer, M.~Mansilla, M.~Masty{\l}o, and S.~Muro.
\newblock Projection constants for spaces of multivariate polynomials, 2022.
\newblock URL: \url{https://arxiv.org/abs/2208.06467v1}.

\bibitem[JL84]{jl}
William~B. Johnson and Joram Lindenstrauss.
\newblock Extensions of {Lipschitz} mappings into a {Hilbert} space.
\newblock In {\em Conference on Modern Analysis and Probability}, volume~26 of {\em Contemporary Mathematics}, pages 189--206. American Mathematical Society, 1984.
\newblock URL: \url{https://web.stanford.edu/class/cs114/readings/JL-Johnson.pdf}, \href {https://doi.org/10.1090/conm/026/737400} {\path{doi:10.1090/conm/026/737400}}.

\bibitem[KRTJ80]{krt}
Hermann K{\"o}nig, James~R. Retherford, and Nicole Tomczak-Jaegermann.
\newblock On the eigenvalues of {$(p,2)$}-summing operators and constants associated with normed spaces.
\newblock {\em Journal of Functional Analysis}, 37:88--126, 1980.
\newblock \href {https://doi.org/10.1016/0022-1236(80)90029-4} {\path{doi:10.1016/0022-1236(80)90029-4}}.

\bibitem[Li26]{maurey}
Siyuan Li.
\newblock The sharp universal constant in nonlinear {Maurey} extension, 2026.
\newblock Hexagon 2612.04589, version 2.
\newblock URL: \url{https://hexagonmath.org/pdf/2612.04589v2}.

\bibitem[MN13]{mn}
Manor Mendel and Assaf Naor.
\newblock Spectral calculus and {Lipschitz} extension for barycentric metric spaces.
\newblock {\em Analysis and Geometry in Metric Spaces}, 1:163--199, 2013.
\newblock URL: \url{https://web.math.princeton.edu/~naor/homepage%20files/cat0-extension.pdf}.

\bibitem[Nao26]{naor}
Assaf Naor.
\newblock De-{H}{\"o}ldering factorization, 2026.
\newblock URL: \url{https://arxiv.org/abs/2609.07564v2}.

\bibitem[NR15]{nr}
Assaf Naor and Yuval Rabani.
\newblock On {Lipschitz} extension from finite subsets, 2015.
\newblock URL: \url{https://arxiv.org/abs/1506.04398v1}.

\bibitem[Rie06]{rieffel}
Marc~A. Rieffel.
\newblock {Lipschitz} extension constants equal projection constants, 2006.
\newblock URL: \url{https://arxiv.org/abs/math/0508097v5}.

\bibitem[Rut65]{rutovitz}
D.~Rutovitz.
\newblock Some parameters associated with finite-dimensional {Banach} spaces.
\newblock {\em Journal of the London Mathematical Society}, 40:241--255, 1965.
\newblock \href {https://doi.org/10.1112/jlms/s1-40.1.241} {\path{doi:10.1112/jlms/s1-40.1.241}}.

\bibitem[Wen02]{wenzel}
J{\"o}rg Wenzel.
\newblock Uniformly convex operators and martingale type.
\newblock {\em Revista Matem{\'a}tica Iberoamericana}, 18:211--230, 2002.
\newblock URL: \url{https://ems.press/content/serial-article-files/38015}.

\end{thebibliography}
